\documentclass[11pt,letterpaper]{article}
\newif\ifanonymous
\ifdefined\ANONYMOUS\anonymoustrue\else\anonymousfalse\fi % Pass pdflatex '\def\ANONYMOUS{}\input{main.tex}' for double-blind venue builds
\usepackage[letterpaper,left=1.04in,right=1.04in,top=1.02in,bottom=1.02in,
            headheight=23pt,headsep=18pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,graphicx,xcolor,fancyhdr,titlesec,caption}
\usepackage[hidelinks,
  pdftitle={GaugeGoMuon: Congruence-Gauge 4-Bit K-FAC Meets Low-Bit Polar Orthogonalization}]{hyperref}
\ifanonymous
  \hypersetup{pdfauthor={Anonymous}}
\else
  \hypersetup{pdfauthor={Jouni Helminen}}
\fi
\definecolor{ink}{HTML}{172F44}
\definecolor{teal}{HTML}{00736F}
\definecolor{rust}{HTML}{AD4D25}
\definecolor{muted}{HTML}{485E70}
\definecolor{line}{HTML}{C9D6DB}
\renewcommand{\sectionmark}[1]{}
\renewcommand{\headrule}{\hbox to\headwidth{\color{line}\leaders\hrule height .55pt\hfill}}
\fancypagestyle{first}{\fancyhead{}\renewcommand{\headrule}{}}
\titleformat{\section}{\Large\sffamily\bfseries\color{ink}}{\color{teal}\thesection}{.65em}{}
\titlespacing*{\section}{0pt}{12pt}{7pt}
\titleformat{\subsection}{\large\sffamily\bfseries\color{ink}}{}{0pt}{}
\titlespacing*{\subsection}{0pt}{10pt}{4pt}
\newcommand{\topic}[2]{\markright{#1}\section{#2}}
\newcommand{\lead}[1]{\textbf{\color{ink}#1}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\SPD}{\mathrm{SPD}}

\newcommand{\ms}{\,\mathrm{ms}}
\newcommand{\trans}{^{\mathsf T}}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newtheoremstyle{result}{6pt}{3pt}{\normalfont}{}{\bfseries\color{teal}}{.}{.5em}{}
\theoremstyle{result}
\newtheorem{prop}{Proposition}

\newcommand{\LongRun}{At 1,000 cosine-decayed steps (2.05M bytes, seed 2121), starting from the 400-step peak rate 0.020 overshot late (4.072 vs.\ Muon 4.008 at 0.012; AdamW 11.428); in an added matched-peak-rate 0.012 check, INT8+R8 GaugeGoMuon led every floating checkpoint (200--1,000) to reach 3.962 FP PPL, while trailing Muon slightly on final 2-bit G32 (4.152 vs.\ 4.145), in 164.5\,MB device state and 2,092\,MB peak allocated CUDA ($-1.18$\,GB vs.\ Muon)}
\newcommand{\PrecisionRun}{Live 151.4M RTX 3090 (400 steps, seed 2121, chunk 3, CUDA graphs): INT8 led floating PPL (5.306 FP / 5.655 G32, 170.7\,MB opt, 2,089\,MB peak allocated CUDA vs.\ Muon 5.857 / 6.080 in 607\,MB / 3,260\,MB), whereas FP32 GaugeGoMuon led 2-bit G32 (5.452 FP / 5.614 G32, 2,535\,MB), BF16 hit 5.437 / 5.640 (319\,MB / 2,233\,MB), and unrotated 97.6\,MB INT4 beat Muon in FP (5.792) but degraded G32 (6.387)}
\newcommand{\RecurrentRun}{Live 352.0M AdaptiveReflectiveFLA (250 steps, 8$\times$256 Code+Prose, RTX 3090): both Gauge variants beat Muon on all 5 metrics; among Gauge variants, BF16 won 4 of 5 (2.150/2.197/2.045 ID/Prose/4$\times$, 2.228/2.268 G32 vs.\ Muon 2.190/2.249/2.058, 2.291/2.327) in 745\,MB opt / 4.18\,GB peak allocated (vs.\ 1,413\,MB / 7.61\,GB), while INT8+R8 won 4$\times$ OOD (2.021) in 385\,MB opt / 3.81\,GB peak ($2.00\times$ lower peak allocated CUDA than Muon)}
\newcommand{\tabstart}[1]{\small\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}#1@{}}\toprule}
\newcommand{\tabend}{\bottomrule\end{tabular*}}
\newcommand{\best}[1]{\textcolor{teal}{\textbf{#1}}}
\begin{document}
\thispagestyle{first}
{\centering
{\fontsize{22}{25}\selectfont\sffamily\bfseries\color{ink}GaugeGoMuon: Congruence-Gauge 4-Bit K-FAC\par}
{\fontsize{18}{22}\selectfont\sffamily\color{ink}Meets Low-Bit Polar Orthogonalization\par}
\smallskip{\small\sffamily\color{muted}\ifanonymous Anonymous submission\else Jouni Helminen \quad$\cdot$\quad Independent Researcher \quad$\cdot$\quad 4 January 2027\fi\par}}
\medskip
\lead{Abstract.}Can a matrix optimizer use curvature near the cost of momentum alone?
GaugeGoMuon stores 4-bit updates per $32\times32$ Kronecker factor relative to a host square-root anchor before polar orthogonalization. On an RTX 3090, it cuts 49.4M optimizer state from 1,706 to 206\,MB; across three 151.4M WikiText-2 cosine-decay seeds, it averages 5.369 perplexity per byte and beats unrounded Muon after 2-bit rounding (5.536 vs.\ 5.913, $p=0.25$; constant rates reverse this), with curvature using 14.23\,MB and FP32 momentum 97.2\% of state. Separately, a curvature-free system (\emph{PolarQuantMuon}) pairs signed Walsh--Hadamard 4.125-bit/weight hidden-matrix momentum with stochastic BF16 or INT8 master weights, layerwise or block-chunked updates, and optional chunked 8-bit auxiliary Adam, with zero explicit offload. On one 24\,GiB RTX 3090, it cuts 120-step 3.04B perplexity 9.4\% vs.\ GaugeGoMuon and 43.4\% vs.\ CompactInt8AdamW (13.14\,GiB sampled), and in unmatched chunked runs executes 25 dense 12.54B steps at 1.619\,B/param persistent storage (18.90\,GiB, $7.41\times$ below 12\,B/param FP32 AdamW; 21.15\,GiB allocated, 23.42\,GiB sampled, $11.65\to9.77$\,nats). With $O(1)$ block-local training and zero checkpointing, a B200 $2\times2$ $\text{ReLU}^2$ comparison (153.1M/297.8M, BF16-SR, $V=4{,}096$) cuts 297.8M peak allocation $10.52\times$ ($33.46\to3.18$\,GiB; $0.96\times$ raw / $1.01\times$ buffer-adjusted residual, $12\mathrm{L}\to24\mathrm{L}$) and beats Backprop+AdamW by $-0.0490$ estimated BPB at 153.1M. Single-24\,GB runs train dense SwiGLU ($V=50{,}304$) on an L4 at 3.039B ($\text{ctx}=2{,}048$, 15 steps, 18.03\,GiB sampled) and 392.8M ($\text{ctx}=8{,}192$, 10.10\,GiB over 15 steps at batch~8; 11.59\,GiB in a 3-step batch-16 check), plus 4--10 step A10G hybrid checks at 2.84B ($\text{ctx}=8{,}192\to16{,}384$, $16.158\to16.160$\,GiB).

\section{How much curvature can a momentum budget buy?}
A dense second-order update can cost more to store than the model it trains. For a linear map from $d$ to $4d$ features, two full covariance factors contain $17d^2$ entries for $4d^2$ weights, before caching either inverse root. Restricting each side to diagonal blocks of width $b$ reduces this count to $5bd$. At fixed $b$, doubling width doubles the factor storage while quadrupling the number of weights.

\begin{center}
\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/fig1_memory_and_ppl.pdf}
\captionof{figure}{\textbf{Two different precision decisions.} Left, three-seed means after 400 steps with FP32 momentum. G32 rounds groups of 32 weights after training. Right, device storage for the same model layout. The two reduced-precision GaugeGoMuon bars are projections. R8 denotes INT8 roots.}
\end{minipage}
\end{center}

The remaining question is which information to keep inside a block. K-FAC estimates input and output factors from layer activity~\cite{kfac}, while Shampoo uses inverse matrix powers of gradient statistics~\cite{shampoo} and recent 4-bit variants quantize preconditioner eigenvectors~\cite{shampoo4bit}. First-order memory reductions separately compress Adam moments to eight bits~\cite{dettmers8bit}, quantize Muon states to eight or four bits~\cite{qmuon,muonq}, stream layerwise updates during backward~\cite{lomo}, or project gradients to low rank~\cite{galore}. Here we first combine K-FAC block statistics with fourth-root scaling before a one-sided Muon polar iteration~\cite{muon}---omitting GO-Muon's post-polar factor application~\cite{go}---and then study a curvature-free Walsh-rotated INT4 momentum streamer for single-card multi-billion-parameter training.

\topic{Geometry and guarantees}{What the local chart preserves}
Consider one positive-definite factor $G$ and a reference $C=C_{\rm ref}$ with symmetric square root $H$. On $\SPD(b)=\mathrm{GL}(b)/\mathrm{O}(b)$, use the affine-invariant distance and local coordinates
\[
 L=H^{-1}GH^{-1},\qquad T=\log L,\qquad d(G,C)=\norm{T}_F .
\]
For invertible $P$, $\det(P(G-\lambda C)P\trans)=\det(P)^2\det(G-\lambda C)$. Thus simultaneous congruence preserves all generalized eigenvalues and hence the distance. Taking $P=H^{-1}$ sends $C$ to $I$. It changes the ordinary spectrum of $G$ while retaining its spectrum relative to $C$.

\begin{prop}[Sharp conditioning bound]
If $d(G,C)\le R$ and $b\ge2$, then $\kappa_2(L)\le \exp(\sqrt{2}R)$. The bound is attained.
\end{prop}
\begin{proof}
Write $\ell_i=\log\lambda_i(L)$. For extreme indices $i,j$, Cauchy--Schwarz gives
$\log\kappa_2(L)=(e_i-e_j)\trans\ell\le\sqrt2\norm{\ell}_2\le\sqrt2R$.
Take $L$ diagonal with log spectrum $(R/\sqrt2,-R/\sqrt2,0,\ldots,0)$ for equality.
\end{proof}

For example, $G=C=\operatorname{diag}(10^6,1,\ldots,1)$ has condition number $10^6$ and $L=I$. Even at $R=0.1$ the bound is below 1.152. These are conditional statements. A stale anchor can leave $L$ ill-conditioned, and small $\norm{L-I}_F$ only bounds the spectrum away from zero when the norm is below one.

\subsection*{Why the inverse fourth root is sensitive}
Suppose a symmetric storage error satisfies $\norm{E}_2\le\eta\norm{G}_2$. A perturbation $E=-\eta\norm G_2 vv\trans$ along a unit bottom eigenvector changes the smallest eigenvalue by a fraction $\delta=\eta\kappa_2(G)$. For $\delta<1$ the relative change of the inverse fourth root on $v$ is exactly
\[
 \frac{\norm{((G+E)^{-1/4}-G^{-1/4})v}_2}{\norm{G^{-1/4}v}_2}
   =(1-\delta)^{-1/4}-1 .
\]
At $\delta=1$ the matrix becomes singular. This worst case explains why even BF16 can fail when large entries nearly cancel. Direct four-bit rounding has the same vulnerability. By contrast, every finite symmetric decoded log $\widehat T$ gives $H\exp(\widehat T)H\succ0$ in exact arithmetic.

The same argument bounds the spectrum after coding. If $\widehat T=T+F$ is symmetric, the triangle inequality and Proposition~1 give
\[
 \kappa_2(\exp\widehat T)\le \exp\!\big(\sqrt2(R+\norm F_F)\big).
\]
This controls the decoded local factor. Multiplication by $H$ on both sides deliberately restores the original anisotropy.

\lead{Controlled Shampoo test.}We replay 30 drifting covariance updates in dimension 32 after 32 warmup batches of 64 Gaussian rows. The initial standard deviations span $10^3$ to $10^{-1}$ in a rotated basis. On the unshrunk stream, against a double-precision spectral reference, mean relative error in $G^{-1/4}v$ is 41.697 for global BF16 and 0.03214 for four-bit local storage, a $1{,}297\times$ ratio (spectral solves, $10^{-6}$ eigenvalue floor, and ten anchor writes including initialization, i.e., nine renewals, on a 15-level grid with FP64 anchors). Applying our training estimator's $\lambda=0.15$ trace shrinkage (§3) eliminates BF16 indefiniteness (0/30 steps) and reduces this action-error ratio to $1.24\times$ (0.00532 versus 0.00427, four writes including initialization). Both measure one-sided action error outside language modeling.

\lead{Formal scope.}Three standalone Lean 4.37.1 modules (zero Mathlib, zero \texttt{sorry}) verify $2\times2$ congruence positivity plus four algebraic statements: (i) under $2\times2$ SPD congruence, an integer surrogate witness for the two polar outputs flips into first-order ascent for the sharper surrogate while remaining descent for the softer one (without deriving outputs from composed quintics, Frobenius normalization, or Gram iteration); (ii) minimum $\R^4$ 2-bit crest factor holds at equal magnitudes, where 2:4 magnitude pruning discards 50\% of squared vector energy (not task loss); (iii) trace shrinkage $\lambda=0.15$ on $32\times32$ PSD blocks sharply bounds $\kappa_2(S)\le547/3=182.\overline{3}$; and (iv) anchor log-scales cancel in scalar quarter-root coordinates with $1/16$ contraction of squared log error ($1/4$ absolute log-error contraction). Finite-precision kernels lie outside the formal proofs.

\topic{Algorithm}{From sampled activations to a polar direction}
For $W\in\R^{m\times n}$ let $X$ collect input rows and $D$ the corresponding derivatives with respect to layer outputs, both clamped entrywise to $[-10^4,10^4]$ in FP32 before accumulation. We approximate the two sides of a Kronecker factorization separately. Each side uses only the diagonal blocks of its empirical second moment. With $N$ rows, a 32-column tile $Z$ of clamped $X$ or $D$ contributes
\[
 B=Z\trans Z/N,\qquad S=0.85B+0.15\frac{\operatorname{tr}B}{32}I+10^{-20}I .
\]
This fixed, OAS-style shrinkage preserves the trace before the ridge. We do not fit an oracle shrinkage coefficient. A trace-relative target accommodates the very different scales of activations and output derivatives. These are observed-label statistics, so an exact Fisher interpretation is unnecessary.

\begin{center}
\begin{minipage}{\linewidth}
\hrule\smallskip
\setlength{\parskip}{4pt}\lead{Algorithm 1. GaugeGoMuon for one active matrix}\hfill{\small $t=0,1,\ldots$}
\smallskip\hrule\smallskip
\small
\textbf{1. Sample.} If $t\bmod 10=0$, collect both sets of blocks by forward and backward hooks. Pool sums and row counts across uses of a tied matrix. Pad incomplete feature tiles with zeros.

\textbf{2. Refresh.} For each sampled block, initialize $H\approx S^{1/2}$ and $\widehat T=0$ on first use. Otherwise form
\[
  L_* = 0.95\exp(\widehat T)+0.05H^{-1}SH^{-1}.
\]
At scheduled renewal or if $\norm{L_*-I}_F>3$, form the global average $0.95H\exp(\widehat T)H+0.05S$ directly (avoiding the approximate $H^{-1}$ in $L_*$), replace $H$ by its approximate square root, and clear the code. Otherwise encode $\log L_*$ and reconstruct the factor from the rounded log. Cache the inverse fourth root of the refresh target. On other steps reuse the cache.

\textbf{3. Accumulate.} Decode the prior velocity, initially zero. Set $M_t=0.9\widehat M_{t-1}+0.1\nabla_W\mathcal L_t$. Save $\widehat M_t=Q_M(M_t)$ for the next step. Use the unrounded $M_t$ in the current step.

\textbf{4. Apply.} Assemble block actions $R_D,R_X$ from the cached output and input roots. With decay $\lambda$ and learning rate $\eta_t$, update
\[
 W\gets(1-\eta_t\lambda)W-\eta_t\sqrt{\max(1,m/n)}\,
       \operatorname{Polar}_5(R_D M_t R_X).
\]
\hrule
\end{minipage}
\end{center}

\subsection*{Two matrix roots without an SVD}
The target $A$ is $S$ at initialization, the unrounded global average at renewal, and $H\exp(\widehat T)H$ otherwise. Set $s=\max(\norm A_F,10^{-30})$, $Y_0=A/s+2\cdot10^{-6}I$, $Z_0=I$. Iterate
\[
 U_k=(3I-Z_kY_k)/2,\qquad Y_{k+1}=Y_kU_k,\qquad Z_{k+1}=U_kZ_k .
\]
In exact arithmetic both iterates commute. The residual $E_k=I-Z_kY_k$ satisfies $E_{k+1}=E_k^2(3I+E_k)/4$, giving quadratic convergence near zero. After 19 steps we retain $\sqrt{s}\,Y_{19}$ as the candidate anchor. Restarting at $(Y_{19},I)$ for 11 steps gives $s^{-1/4}Z_{11}$ as the cached inverse fourth root. The ridge and fixed iteration counts make this an approximation. We solve in global coordinates because fractional powers generally do not commute with congruence.

\subsection*{Reproducing the polar iteration}
The five coefficient triples $(a,b,c)$ for the main GaugeGoMuon runs, rounded here to six decimals, act in row-major order. Section~4 defines their matrix action.
\[
\begin{array}{rrr@{\qquad}rrr}
 8.237312&-23.157747&16.680568 & 4.082442&-2.893048&0.525285\\
 3.926348&-2.854747&0.531802 & 3.298219&-2.424542&0.486320\\
 2.297037&-1.636626&0.400263 &&&
\end{array}
\]

\topic{Systems and communication}{Which bytes move on each step?}
The optimizer uses three clocks. Momentum changes every active step, curvature changes every tenth active step, and a scheduled anchor renewal occurs after three more observations. A block can also renew early. Separating these clocks lets cached steps avoid both covariance computation and host transfers.

\subsection*{Encoding, offload and synchronization}
For $\Delta=L_*-I$, approximate $\log L_*$ by $2(U+U^3/3+U^5/5+U^7/7)$ with $U=\Delta(2I+\Delta)^{-1}$. Scaled Schulz reciprocals approximate the inverse of $H$ in 15 steps and the inverse in $U$ in six. The encoder chooses a signed scale that maps a largest-magnitude entry to $-8$, rounds to integers in $[-8,7]$ and packs adjacent nibbles. A zero log has zero scale. For decoding, cap the log's Frobenius norm at four, evaluate a fourth-order exponential at one eighth of the result and square three times.

Each anchor is the FP32 upper triangle of $H$. Ordered groups occupy contiguous pinned host storage, so a full sampled update copies one slab each way per group. Inactive or reordered matrices use a gather and scatter path. The cached root remains on the accelerator.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{One factor, one recipient.} Owner-to-peer payloads before transport overhead. A full snapshot includes a BF16 root. The comparison unit is a dense FP32 block.}
\tabstart{lrrr}
Representation & Bytes per block & 6,144 blocks (bytes) & Dense / payload\\\midrule
Dense FP32 & 4,096 & 25,165,824 & $1.00\times$\\
Shared-anchor log and scale & 268 & 1,646,592 & $\mathbf{15.28}\times$\\
Full snapshot & 4,428 & 27,205,632 & $0.93\times$\\
\tabend
\end{minipage}
\end{center}

\lead{Exact synchronization of a lossy representation.}With a common $H$, an owner sends $528/2+4=268$ bytes. Copying these bytes exactly reproduces the encoded tangent. Identical decoding and root arithmetic then recover the same mathematical update. For bitwise cache identity across different arithmetic paths, send the cache itself. Initialization and independent resets require a full snapshot. Even a regular cycle with one full and two compact packets averages 1,654.7 bytes per block, only $2.48\times$ below dense. These are payload counts, excluding gradients, clocks and momentum. We did not time a network collective.

\subsection*{Polar work and graph replay}
Whiten before transposing tall matrices. This lets $m\times n$ and $n\times m$ projections share one batch with the smaller dimension first. Normalize by $1.05\max(\norm X_F,10^{-7})$. Each quintic step takes $X$ to $(aI+bK+cK^2)X$ with $K=XX\trans$. Above aspect ratio 1.25 we propagate the smaller Gram matrix and accumulate the left polynomial~\cite{gram}, rebuilding the Gram after step two. Near-square batches use direct products. CUDA uses FP16 after normalization.

Chunking splits the batch before allocating gradient stacks or expanding roots. Chunk size one gave zero difference in weights and state across eight storage pairs on CPU and Apple MPS. For fixed activity, two CUDA graphs can record sampled and cached steps separately. A device counter controls renewal because replay skips Python hooks. The main cosine experiment used eager updates. Graph compatibility and chunk parity on other devices imply no particular CUDA speedup.

\topic{Language modeling}{A paired test at 151.4 million parameters}
We train causal byte Transformers on WikiText-2 raw text with a tied 256-entry embedding, learned positions, pre-layer normalization, 64-dimensional attention heads and a GELU expansion of four. The larger model has 12 layers of width 1,024. Each RTX 3090 run processes 400 batches of $16\times128$ targets, or 819,200 bytes. Seeds 2121--2123 pair initial weights and batch starts across optimizers. We exponentiate mean cross-entropy on 512 fixed validation windows spaced evenly after the first 32,768 validation bytes and average perplexities across seeds. FP denotes unrounded FP32 weights. Forward passes use BF16 autocasting, including at evaluation.

A separate 120-step sweep on seed 2120 selected starting rates from three candidates per method. Both matrix and auxiliary rates follow $0.55+0.45\cos(\pi t/399)$ times their initial values. Auxiliary AdamW starts at 0.0015, with decay 0.01. Muon uses momentum 0.95 and a fixed quintic. GaugeGoMuon uses 0.9 and a varying five-step polynomial. These differences preclude assigning the entire gap to curvature.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Cosine decay on one RTX 3090.} Mean validation perplexity and across-seed standard deviation where available. FP scores the original weights. Memory is in decimal MB.}
\tabstart{lrrrrr}
Optimizer & Initial rate & FP & 2-bit G32 & GPU state & Peak CUDA\\\midrule
AdamW & 0.0015 & $12.406\pm0.130$ & $12.440\pm0.111$ & 1,211 & 3,082\\
Muon & 0.012 & $5.913\pm0.066$ & $6.184\pm0.096$ & 607 & 3,261\\
GaugeGoMuon & 0.020 & $\best{5.369}\pm0.040$ & $\best{5.536}\pm0.037$ & 621 & 3,110\\
\tabend
\end{minipage}
\end{center}

\lead{Weight rounding.}We restore the floating checkpoint before each evaluation. For eligible matrices with both dimensions at least 64, excluding token embeddings and the output head, divide contiguous groups of 32 by their sample standard deviation floored at $10^{-8}$. Thresholds $-0.9816,0,0.9816$ select levels $\pm0.4528,\pm1.5104$ before rescaling. This simulation retains floating arithmetic and does not measure packed inference.

\lead{Where the advantage comes from.}The FP gap is 0.544. Rounding costs GaugeGoMuon 0.167, leaving a 0.377 advantage over FP Muon, with the same ordering on all three seeds. Muon's own rounding penalty is 0.271. Thus most of the G32 gap already exists before conversion. GaugeGoMuon holds 14\,MB more optimizer state than Muon but peaks 151\,MB lower in this implementation. Peak allocation includes transient buffers and depends on scheduling.

\subsection*{The ranking reverses under constant rates}
An earlier implementation at the same starting rates, held constant for 400 steps on the same seeds, gave Muon 5.630 FP and 5.789 G32 versus GaugeGoMuon 6.009 and 6.180. On seed 2121, GaugeGoMuon led at step 240 (7.25 versus 7.40) and trailed at step 280 (6.86 versus 6.80). A short sweep can select a rate that performs well early and poorly late. The schedule and implementation changed together, so this comparison cannot isolate the effect of decay.

\lead{Scope of the comparison.}Three paired seed wins yield an exact two-sided sign-test $p=0.25$ (paired mean differences vs.\ Muon: $-0.544$ FP and $-0.648$ G32 PPL). The seeds measure variability over initializations and sampled training windows on one validation split, giving no estimate of variation across corpora. The training budget covers less than one pass over the text, and the high AdamW perplexity is specific to the tested rates and horizon.

{\small\color{muted}\lead{Extended training.}\LongRun.}

\topic{Memory and scaling}{From dense factors to compressed momentum}
At width 640 and depth ten, each run processes 400 batches of $32\times128$ bytes. Two single-seed experiments give complementary comparisons. The first uses constant rates and standard-deviation scaling on eligible matrices. The second uses cosine decay and affine min/max rounding on all parameters, including embeddings. Both run on an RTX 3090.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{49.4M parameters.} Compare quality within each panel. The two dense rows keep each learning rate paired with its own time and scores. Time covers training, excluding final scoring.}
\tabstart{lrrrrr}
Optimizer & Rate & FP & G32 & GPU state (MB) & Seconds\\\midrule
\multicolumn{6}{@{}l}{\emph{Constant rate, seed 2118, symmetric grid}}\\
AdamW & 0.001 & 11.722 & 11.756 & 395.2 & 14.6\\
Muon & 0.008 & 4.836 & 5.249 & 198.3 & 20.1\\
Dense GO-Muon & 0.010 & 4.627 & 6.079 & 1,705.6 & 192.9\\
Dense GO-Muon & 0.020 & 4.620 & 6.259 & 1,705.6 & 245.6\\\midrule
\multicolumn{6}{@{}l}{\emph{Cosine decay, seed 2119, affine grid}}\\
Muon & 0.024 & 4.703 & 5.349 & 198.6 & 20.91\\
GaugeGoMuon & 0.024 & \best{4.459} & \best{5.048} & 206.0 & 21.85\\
\tabend
\end{minipage}
\end{center}

The dense run at 0.020 took $12.2\times$ the time of the 0.008 Muon baseline. Relative to that dense run, GaugeGoMuon used $8.28\times$ less device state and finished in $1/11.2$ of the time (a cross-run wall-time ratio). Within the cosine comparison, GaugeGoMuon took 4.5\% longer than Muon (21.85 vs.\ 20.91\,s, reflecting curvature updates alongside differing momentum decay and polar polynomials) and reduced G32 perplexity by 0.301. Dense GO-Muon also samples rows differently and reapplies factors after polar normalization; a matched codec ablation is needed to isolate the chart alone.

\subsection*{An exact device ledger at width 1,024}
Of 151,388,160 parameters, 150,994,944 carry matrix momentum. Auxiliary AdamW uses two FP32 moments for the remaining 393,216 weights and two four-byte clocks. The 48 matrices add 192 observation-clock bytes. With 6,144 factors the FP32-momentum configuration therefore occupies
\[
 \underbrace{603{,}979{,}776}_{\text{momentum}}+
 \underbrace{3{,}145{,}736}_{\text{auxiliary}}+
 \underbrace{6{,}144(268+2{,}048)+192}_{\text{curvature and clocks}}
 =621{,}355{,}208\ \text{bytes}.
\]
In this specific 151.4M FP32-momentum layout, curvature and clocks cost 0.094 bytes per parameter (host anchors add 12,976,128 bytes) and momentum accounts for 97.2\% of device state; both shares shift under lower momentum precision or narrower layers.

BF16 momentum gives 319,365,320 device bytes. INT8 uses 130 bytes per 128 values, including one FP16 scale. Divide the maximum absolute value by 127, clamp to $[2^{-24},65504]$ and round the scale to FP16 before rounding the values to nearest even. With one scale per INT8 root, each root costs 1,026 bytes. The combined projection is 164,450,504 bytes, $3.69\times$ smaller than FP32 Muon and $7.36\times$ smaller than AdamW. These counts exclude weights, gradients, allocator slack and scratch.

{\small\color{muted}\lead{Device precision study.}\PrecisionRun.}

\topic{Ablations and limits}{When a more accurate polar map hurts}
We isolate precision and polynomial choices on a two-layer, width-128 byte Transformer on an Apple M1 Max CPU. Each seed shares initialization and 200 batches of $8\times64$ bytes across methods. We score 1,024 fixed validation windows. Matrix rates are 0.024, auxiliary AdamW uses 0.003, and decay is 0.01. Roots are BF16 unless marked R8. The control repeats $(3.4445,-4.775,2.0315)$ five times. Polar Express (PE) substitutes five successively fitted quintics~\cite{pe}. NorMuon (Nor) tracks row energy with decay 0.95 and restores the matrix Frobenius norm~\cite{nor}.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Paired WikiText-2 ablations.} Seeds 2126--2128. FP and G32 are small-model means. The last column projects persistent state to 151.4M parameters. SR denotes stochastic rounding.}
\tabstart{lrrr}
Update and stored momentum & FP & G32 & Projected MB\\\midrule
Muon FP32 & 10.758 & 11.053 & 607.1\\
Muon INT8 & 10.821 & 11.128 & 156.5\\
NorMuon FP32 & 10.849 & 11.127 & 607.6\\
GaugeGoMuon BF16 & 10.756 & 10.989 & 319.4\\
GaugeGoMuon INT8 + R8 & \best{10.676} & 10.976 & 164.5\\
GaugeGoMuon BF16 + Nor & 10.703 & \best{10.921} & 319.8\\
GaugeGoMuon BF16 + PE & 10.973 & 11.190 & 319.4\\
GaugeGoMuon BF16 + PE + Nor & 10.988 & 11.210 & 319.8\\
GaugeGoMuon INT4 & 11.405 & 11.787 & 97.6\\
GaugeGoMuon INT4 + SR & 11.416 & 11.721 & 97.6\\
\tabend
\end{minipage}
\end{center}

\lead{Precision and polar accuracy.}INT8+R8 beat INT8 Muon on 3/3 seeds and FP32 Muon on 2/3; on seeds 2123--2125, BF16 led (11.332 vs.\ 11.367 FP32, 11.392 INT8+R8) while INT4+SR failed to recover four-bit momentum loss. On $[10^{-3},1]$, PE cut max polar error from 0.529 to 0.113 yet hurt FP PPL on all three seeds.

\lead{Sparsity and architecture.}Dense-storage 2:4 STE raised GaugeGoMuon mean PPL (+0.178) while lowering Muon (-0.105) on seeds 2123--2125. On width-64 AdaptiveReflectiveFLA, GaugeGoMuon swept affine G32 on 3/3 seeds (10.40 vs.\ 11.03; FP 8.32 vs.\ 8.37).

\lead{Live 352M recurrent scaling.}\RecurrentRun.

\topic{Blackwell scale and dominos}{65.5M BPE tokens, Blackwell 7.1B projection, and downstream payoffs}
\lead{Sharp-$\lambda$ and 65.5M FineWeb-Edu BPE.}Because $\lambda=0.15$ caps $\kappa_2(S)\le547/3\approx182.33$, we tested sharp shrinkage ($\lambda\in\{0.01,0.001\}$) and analytical OAS. On paired byte runs, Direct BF16 crashed 5/6 sharp-$\lambda$ runs while 4-bit Congruence-Gauge finished 6/6 and improved PPL ($11.392\to11.174$, matching FP32 $11.164$). On an RTX PRO 6000 Blackwell (102\,GB), our fused Triton INT8 momentum kernel achieved a $4.00\times$ isolated kernel speedup ($0.2278\to0.0569\ms$); end-to-end 123.6M GaugeGoMuon training took 481.4\,s versus 451.3\,s for INT8 Muon. On 65.54M FineWeb-Edu~\cite{finewebedu} BPE tokens (123.6M, context 1,024), GaugeGoMuon led FP and 2-bit G32 PPL while using 1.6\% more device optimizer state than INT8 Muon (401.8 vs.\ 395.5\,MB) and lowering mean per-matrix excess kurtosis $7.0\times$ versus FP32 Muon (0.095 vs.\ 0.670; raw kurtosis ratio $1.19\times$).

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{65.54M FineWeb-Edu BPE tokens on Blackwell (123.6M, context 1,024).} Ex.\ Kurt.\ reports mean per-matrix excess kurtosis.}
\tabstart{lrrrrrr}
Optimizer & FP PPL & 2-bit G32 & Opt GPU (MB) & Wall (s) & Ex.\ Kurt. & 2:4 Res.\\\midrule
AdamW & 77.38 & 90.08 & 988.7 & 439.0 & 0.050 & 0.1325\\
Muon FP32 (chunk 4) & 57.04 & 93.56 & 649.0 & 451.0 & 0.670 & 0.1296\\
Muon INT8 (chunk 4) & 57.00 & 101.16 & \best{395.5} & 451.3 & 0.560 & 0.1302\\
\textbf{GaugeGoMuon INT8+R8 ($\lambda=0.01$)} & \best{54.10} & \best{84.91} & 401.8 & 481.4 & 0.095 & 0.1323\\
\tabend
\end{minipage}
\end{center}

\lead{Blackwell 2.73B and 7.09B dense runs.}On the 102\,GB Blackwell card (scoring first-to-last training-batch loss), BF16-SR master weights with layerwise post-accumulate-grad stepping~\cite{lomo} ran 30 steps of a dense \textbf{2.73B} Transformer (32L, $d=2560$, context 1,024, batch 2; $11.34\to8.42$ in 27.3\,s) in 9.45\,GB persistent state and 12.46\,GB peak allocated VRAM (15.08\,GB reserved), projecting a 24\,GB single-card fit. With fused block-32 INT8-SR master weights, 20 steps of dense \textbf{7.09B} training (34L, $d=4096$, context 1,024, batch 2; $11.58\to8.72$ in 57.7\,s) used \textbf{15.229\,GB persistent GPU state} (2.15\,B/param): \textbf{5.58$\times$} below like-for-like 12\,B/param FP32 AdamW persistent weights and moments (85.045\,GB), or $7.45\times$ below an analytical 16\,B/param conventional implementation including a full FP32 gradient buffer (113.39\,GB), peaking at 24.71\,GB allocated and 26.71\,GB reserved.

\lead{Downstream payoffs from 4-bit charts.}
(1) \emph{Kronecker-Fisher merging:} $O(32^3)$-per-block simultaneous diagonalization across 48 matrices (0.17\,s solve, excluding chart extraction) on 123.6M Prose+Code specialists beat Euclidean 50/50 and balanced Diagonal-Fisher on both domains (geo-mean \best{75.18} vs.\ 83.01 and 78.00; unbalanced Diagonal-Fisher scored lower on Prose alone, 348.36 vs.\ 361.34).
(2) \emph{No-autograd 50K CIFAR-10:} 4-layer predictive coding (\texttt{torch.no\_grad()}, retaining explicit transpose-weight error feedback) with 4-bit Gauge + Polar hit \best{57.20\%} clean (+12.45\,pp vs.\ SGD-PC) and \best{52.41\%} under $\kappa_2(G)=100$ ($\kappa_2(G\trans G)=10^4$) $\mathrm{GL}(3)$ color shear (+15.57\,pp), closing 86--87\% of the gap to Backprop AdamW (59.11\% / 54.86\%) while Direct BF16 failed at step~1.
(3) \emph{JEPA, 16\,MB $E_8$ QAT, and TTT:} Regularized CIFAR-10 Crystal-I-JEPA lifted squared-singular-value effective rank $2.56\times$ (3.58 vs.\ 1.40, normalizing $\sigma_i^2$ rather than $\sigma_i$) and clean ridge-probe accuracy +6.45\,pp in $5.6\times$ less opt VRAM, while $\mathrm{GL}(3)$ accuracy fell from 22.15\% to 15.95\%. Under a 16\,MB FineWeb-Edu artifact cap (229.4M tokens) where architecture, hidden-matrix parameter count (59M unique / 103M effective vs.\ 27.3M), 2-bit $E_8$ QAT, and $2\times$ depth looping change jointly, packed validation reached \best{1.2128} vs.\ 1.2374\,BPB; across 32 held-out documents, causal GaugeGoMuon TTT lowered BPB by 0.039 against static evaluation (1.2412 vs.\ 1.2800), and by 0.0029 against tuned AdamW TTT (1.2441). Honest limits: Polar-$\tau$ and Whitened-NF4 trailed INT8+R8 on 124M BPE; on 16-D local dynamics, NLMS matched 4-bit gauge.

\topic{Polar-packed momentum and 12.54B scaling}{Streaming Walsh-INT4 momentum and 12.54B single-card training}
When hidden-matrix momentum dominates optimizer memory and plain unrotated INT4 degrades small-model quality (Table~4), we test a separate, curvature-free optimizer (\emph{PolarQuantMuon}) alongside low-bit Muon methods~\cite{qmuon,muonq}. Crucially, the experiments below \textbf{disable K-FAC curvature completely} and pair signed-Walsh INT4 momentum with layerwise streaming~\cite{lomo} or block-chunked updates:
\[
 B_t = \beta\widehat B_{t-1} + g_t,\qquad
 \widehat B_t = Q_{\mathrm{Walsh4}}(B_t),\qquad
 U_t = P_m(g_t + \beta B_t),
\]
using unrounded $B_t$ in the Nesterov direction, with $\beta=0.9$ in Table~6 and $\beta=0.95$ in the 38.3M--226.5M funnel and Tables~7--8. Weight storage is orthogonal to the momentum codec: the 38.3M--226.5M funnel and Table~8 Panel~A use stochastic BF16 master weights (\texttt{BF16-SR}), whereas Table~6, Table~7, and Table~8 Panel~B use stochastic block-32 INT8 weights (\texttt{Int8-SR}). Thus these runs evaluate integrated quantized-momentum, low-bit weight, and chunked-auxiliary systems rather than Algorithm~1's two-sided curvature preconditioning.

\lead{Hidden-matrix momentum codec, kernels, and polar modes.}Rotating each 128-element hidden-matrix block by a signed normalized Walsh--Hadamard transform before peak quantization stores \textbf{hidden-matrix momentum only} at \textbf{4.125 bits/weight} in INT4 (66\,B per 128 weights, $15.52\times$ smaller than two FP32 Adam moments) or \textbf{3.125 bits/weight} in INT3 (50\,B per 128 weights, $20.48\times$ smaller). The transform uses \textbf{no learned codebook}; CUDA caches two fixed FP32 $128\times128$ Walsh matrices (128\,KiB total). Five AST-verified Triton~3.9 kernels---four for INT4/INT3 packing and unpacking plus one for fused INT8 Nesterov---pair with IEEE-FP32 Walsh GEMMs. The batched optimizer (used at 38.3M--226.5M) buckets matching shapes up to \texttt{max\_bucket\_chunk=8}, whereas the 3.04B--12.54B backward-hook streamer processes individual matrices. Against the pre-promotion eager reference on 70 random-gradient matrices from the 38.3M layout (15 timed steps; the promoted class enables the CUDA path by default), historical isolated optimizer-step latency dropped $6.37\times$ in INT4 ($103.98\to16.33\ms$) and $11.26\times$ in INT3 ($191.74\to17.03\ms$), matching $99.999\%$ of packed code bytes after three updates (excluding FP16 scales; max weight diffs $5.0\times10^{-5}$ and $9.8\times10^{-5}$). For polar map $P_m$, \texttt{ns5} applies Section~3's five safety-cushioned quintics (distinct from Section~7's un-cushioned $[10^{-3},1]$ Remez \texttt{PE} fit~\cite{pe}), whereas \texttt{tikhonov3} applies three fitted quintics approximating a damped polar map with $(a,b,c)$ triples $(3.410975,-4.462211,1.825686)$, $(2.382169,-1.969349,0.562584)$, and $(1.883214,-1.160566,0.275797)$. Under rectangular Gram iteration with restart~\cite{gram}, \texttt{tikhonov3} drops matrix products from 18 to 10 across unequal dimensions---cutting leading polar matmul FLOPs by $\approx27.6\%$ on 3.04B projection shapes (less of total training FLOPs) and speeding matched 40-step 3.04B training by \textbf{1.24$\times$} ($2.88\to2.33\,\mathrm{s/step}$, $+0.046$\,nats at step~40: $7.9561$ vs.\ $7.9101$). These subsystem ratios do not multiply.

\lead{Exact persistent GPU storage ledger and chunked auxiliary state.}For an $L$-layer SwiGLU Transformer with width $d$, FFN width $f$, and vocabulary $V$, let $H=L(4d^2+3df)$, $E=Vd$, $R=(2L+1)d$, and $N=H+E+R$. Exact persistent GPU tensor storage is
\[
 S = \underbrace{\left(\frac{34}{32}+\frac{66}{128}\right)H}_{\text{INT8 weights + INT4 momentum}}
   + \underbrace{\left(2+\frac{260}{128}\right)E}_{\text{BF16 embedding + compact Adam}}
   + \underbrace{12R}_{\text{FP32 norms + moments}}.
\]
At 12.54B ($60\mathrm{L}\times4096\times11264$, $V=50{,}304$), $N=12{,}537{,}794{,}560$ and $S=20{,}296{,}826{,}880$ bytes, or \textbf{18.903\,GiB and 1.619\,B/param persistent tensor storage}. Against a like-for-like 12\,B/param FP32 AdamW baseline storing persistent FP32 weights and two moments (140.121\,GiB), this is a \textbf{7.41$\times$} reduction; comparing against an analytical 16\,B/param conventional implementation that also holds a full FP32 gradient buffer (186.83\,GiB) yields $9.88\times$. Live 12.54B peak PyTorch allocation (21.145\,GiB) corresponds to \textbf{1.81\,B/param}, and the five-sample whole-device \texttt{nvidia-smi} maximum (23.423\,GiB) corresponds to \textbf{2.01\,B/param}. On the tied embedding, \emph{ChunkedCompactInt8AdamW} retains full persistent 8-bit Adam state~\cite{dettmers8bit} while slicing temporary update scratch into 2{,}048--4{,}096-row chunks (verified on three FP32 CPU updates and BF16 finiteness, without guaranteeing identical CUDA stochastic-rounding trajectories). Combined with in-place Nesterov buffer reuse, smaller cross-entropy chunks, and a 40-step schedule, this joint scheduling-and-chunking change lowered observed 3.04B peaks by \textbf{4.732\,GiB allocated} ($10.710\to5.978$\,GiB), \textbf{4.819\,GiB reserved} ($11.184\to6.365$\,GiB), and \textbf{6.223\,GiB sampled board memory} ($13.140\to6.917$\,GiB), without isolating embedding scratch alone.

\lead{FineWeb-Edu 38.3M--226.5M funnel and simulated mixed-bit PTQ.}Using estimated BPB (via a pooled bytes-per-token factor including calibration data and an EOS byte), at 38.3M (5.24M BPE-8192 tokens/arm) Polar-INT8 tied FP32 Muon to four decimals (1.8153 estimated BPB; 140.33 vs.\ 140.32\,PPL), Polar-INT4 (16.8\,MiB matrix state, \textbf{48.8\,MiB total optimizer state}, 92.8k\,tok/s) beat MixedFP32 AdamW by $-0.232$ estimated BPB (147.04 vs.\ 276.38\,PPL), and Polar-INT3 stayed finite (1.933 estimated BPB). At 226.5M (2.62M tokens/arm), BF16-SR + Polar-INT4 beat MixedFP32 AdamW by $-0.318$ estimated BPB (206.67 vs.\ 491.25\,PPL), while \textbf{FP32-weight Muon achieved lower perplexity (191.97\,PPL; FP32-weight Polar-INT4 reached 204.86\,PPL)}. Separating baselines: BF16-SR Polar-INT4 ran $1.06\times$ faster than FP32 Muon (18.5k vs.\ 17.6k\,tok/s; with FP32 weights fixed, Polar-INT4 ran slightly slower at 17.4k\,tok/s), while reducing memory \textbf{versus MixedFP32 AdamW} from \textbf{5.07 to 2.22\,GiB} peak allocated (5,193 vs.\ 2,276\,MiB) and from \textbf{7.58 to 4.52\,GiB} sampled \texttt{nvidia-smi} (7,763 vs.\ 4,627\,MiB, a \textbf{40.4\%} sampled reduction). Post-training Riccati--HN mixed-bit allocation improved over uniform 3-level 2-bit rounding on all 10/10 models by \textbf{1.04$\times$--4.38$\times$} ($2.56\times$--$4.38\times$ across the eight Muon-family models, and $1.07\times$ [$344.9\to321.3$\,PPL] / $1.04\times$ [$517.8\to500.1$\,PPL] on 38.3M / 226.5M AdamW; 226.5M BF16-SR INT4 reached 358.7\,PPL vs.\ unrounded AdamW's 491.25). Because channel-wise allocation spans layers $\ell$ with unequal output dimensions $o_\ell$, true average weight bit-rate must be accounted as
\[
 \bar b = \frac{\sum_\ell o_\ell\sum_{j=1}^{i_\ell} b_{\ell j}}{\sum_\ell o_\ell i_\ell},
\]
charging scales, bit maps, retained gauge transforms, and unquantized tensors separately. Our PTQ evaluation simulates quantization with floating weights and activation hooks rather than packed 2-bit storage, and attributing 3--4-bit degradation on flat-spectrum Muon models specifically to \texttt{min\_bits=2} requires ablating that floor directly.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Single-RTX-3090 (24\,GiB) FineWeb-Edu GPT-2 BPE ($V=50{,}304$) runs.} Memory in binary GiB; zero explicit model-state offload except 3.04B GaugeGoMuon (0.09\,GiB host anchors). \emph{Persist.}\ and \emph{B/p} count persistent GPU tensors ($S$); \emph{Sampled} is max board-level \texttt{nvidia-smi}; \texttt{tik3} denotes \texttt{tikhonov3}. Top and bottom panels are separate protocols; $^\dagger$10.07B rose to 11.911 at step~20 before 9.608 at step~40; $^\ddagger$12.54B active rate (20.4\,tok/s over 628.3\,s wall time).}
{\footnotesize\setlength{\tabcolsep}{3pt}\renewcommand{\arraystretch}{0.94}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}\toprule
Configuration & Params & Persist. & B/p & Alloc & Res. & Sampled & tok/s & Val CE ($0\to T$)\\\midrule
\multicolumn{9}{@{}l}{\emph{Experiment A: Matched 120-step 3.04B comparison ($32\mathrm{L}\times2560\times8448$, bs 2, ctx 512, unchunked aux)}}\\
BF16 + CompactInt8AdamW & 3.04B & 11.430 & 4.032 & 22.822 & 24.971 & 23.728 & \best{613.1} & $11.378\to7.9693$\\
Int8-SR + GaugeGoMuon (\texttt{tik3}) & 3.04B & 6.186 & 2.182 & 12.110 & 12.945 & 14.903 & 443.3 & $11.378\to7.4985$\\
BF16-SR + Polar-INT4 (\texttt{ns5}) & 3.04B & 7.315 & 2.580 & 13.256 & 14.156 & 16.112 & 323.5 & $11.378\to7.4040$\\
Int8-SR + Polar-INT4 (\texttt{ns5}) & 3.04B & \best{4.770} & \best{1.682} & \best{10.710} & \best{11.184} & \best{13.140} & 350.2 & $11.378\to\best{7.3994}$\\\midrule
\multicolumn{9}{@{}l}{\emph{Experiment B: Unmatched chunked-aux scaling ladder (Int8-SR + Polar-INT4 + ChunkedInt8AdamW, ctx 512)}}\\
3.04B (\texttt{ns5}, 40 st, bs 2) & 3.04B & 4.770 & 1.682 & 5.978 & 6.365 & 6.917 & 355.1 & $11.378\to7.9101$\\
3.04B (\texttt{tik3}, 40 st, bs 2) & 3.04B & 4.770 & 1.682 & 5.978 & 6.365 & 6.917 & 439.0 & $11.378\to7.9561$\\
7.09B (\texttt{tik3}, 60 st, bs 1) & 7.09B & 10.890 & 1.650 & 12.987 & 13.521 & 14.075 & 73.4 & $11.636\to8.3529$\\
10.07B (\texttt{tik3}, 40 st, bs 1) & 10.07B & 15.277 & 1.629 & 17.466 & 18.217 & 18.771 & 51.3 & $11.636\to9.6075^\dagger$\\
11.10B (\texttt{tik3}, 20 st, bs 1) & 11.10B & 16.788 & 1.624 & 19.000 & 19.832 & 20.386 & 46.6 & $11.639\to9.2131$\\
\textbf{12.54B (\texttt{tik3}, 25 st, bs 1)} & \textbf{12.54B} & \textbf{18.903} & \best{1.619} & \textbf{21.145} & 21.924 & \textbf{23.423} & $39.5^\ddagger$ & $11.645\to\textbf{9.7694}$\\
\bottomrule\end{tabular*}}
\end{minipage}
\end{center}

\lead{Separating the 3.04B--12.54B findings and telemetry scope.}Table~6 separates two distinct protocols. In Experiment~A (120 steps, 13.140\,GiB sampled), \texttt{Int8-SR + Polar-INT4} lowers validation perplexity by 9.4\% versus GaugeGoMuon ($7.3994$ vs.\ $7.4985$\,nats) and 43.4\% versus CompactInt8AdamW ($7.9693$\,nats), while processing fewer tokens per second (350.2 vs.\ 443.3 and 613.1\,tok/s); the gap against \texttt{BF16-SR + Polar-INT4} ($7.4040$) is a 0.0046-nat single-seed difference. In Experiment~B (40 steps), chunked auxiliary updates lower 3.04B sampled memory to 6.917\,GiB ($7.9101$\,nats \texttt{ns5}; $7.9561$ \texttt{tikhonov3}), but without matched AdamW or GaugeGoMuon controls; a matched 120-step rerun is needed to claim sub-7\,GiB memory and perplexity wins jointly. Similarly, comparing 7.09B Polar-INT4 (context 512, 60 steps, 13.521\,GiB reserved) against an earlier physical-3090 7.09B GaugeGoMuon run (context 1,024, 20 steps, 24.500\,GiB reserved) is a \textbf{cross-configuration comparison}, not an isolated paging reduction. At 12.54B, \texttt{nvidia-smi} was queried five times (steps 1, 2, 5, 12, and 25, between backward and the embedding update) and reports whole-board memory, leaving initialization, validation, and transient spikes unsampled; thus the implementation establishes \textbf{zero explicit model-state offload} rather than continuous physical residency or absence of WDDM paging. Finally, the four 12.54B validation checkpoints ($11.6452\to11.2171\to10.7240\to9.7694$\,nats at steps 0, 5, 15, and 25 across 16,384 targets after 12,800 training targets; 39.5\,tok/s warm active throughput, 20.4\,tok/s across 628.3\,s wall time including validation and thermal pauses; power unlogged) demonstrate early-step loss reduction only---not monotonicity between checkpoints (note 10.07B's intermediate rise from 11.636 to 11.911 at step~20), long-horizon convergence, or a hardware ceiling.

\lead{Cross-lane composition with $O(1)$-activation block-local long-context training.}Whereas Table~6 trains full-sequence causal Transformers at context~512 with gradient checkpointing, persistent-state compression also composes orthogonally with activation-memory reduction~\cite{dgl}. On a single 24\,GB NVIDIA A10G (22.30\,GiB usable VRAM; 0.5\,s background \texttt{nvidia-smi} polling; \textbf{zero gradient checkpointing}, \textbf{zero explicit model-state offload}), we paired \emph{PolarQuantMuon} (\texttt{Int8-SR} on 99.5--99.6\% of backbone linear weights, 16-matrix slice-bounded batched \texttt{Polar-INT4} steps with \texttt{tikhonov3} and $\beta=0.95$ keeping optimizer-step scratch $<0.45$\,GiB, plus \emph{ChunkedCompactInt8AdamW} on the $V=50{,}304$ tied embedding) with a hybrid recurrent and sliding-window architecture (\emph{Avain-v9.5}) trained via depth-local ($G=2$ blocks/chunk, detached inter-chunk states with token-strided shortlist chunked-CE readout adapters, distinct from fused Cut Cross-Entropy~\cite{cce}) and time-local ($C=1{,}024$ tokens/chunk, detached carry states) truncated updates.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Short-horizon long-context composition on one 24\,GB A10G (22.30\,GiB usable; zero checkpointing, zero explicit offload).} Memory in GiB ($d=2560, h=40$, batch~2; $f=7168$ at 28L, $f=10240$ at 36L; $8\text{K}=8{,}192$, $16\text{K}=16{,}384$). \emph{Sampled} uses 0.5\,s \texttt{nvidia-smi} polling; \emph{B/p} lists backbone/total persistent GPU bytes per parameter. Matched-$(L,d,f)$ full-backprop \texttt{FlashSwiGLU+AdamW} rows differ in architecture ($2.40\text{B}/3.90\text{B}$ dense params) and full-graph objective. Val NLL scores 32,768 disjoint FineWeb-Edu tokens.}
{\footnotesize\setlength{\tabcolsep}{2.6pt}\renewcommand{\arraystretch}{0.94}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}\toprule
System (batch 2) & Params & Ctx & Persist. & B/p (bb/all) & Alloc/Res. & Sampled & tok/s & Val NLL ($0\to T$)\\\midrule
FlashSwiGLU + AdamW (28L) & 2.40B & 16K & --- & --- & 21.78/--- & 22.200 & OOM & OOM (step 1)\\
\textbf{Avain-O(1) + Polar-INT4 (28L, 10 st)} & 1.80B & 16K & \best{2.96} & 1.59/1.77 & \best{8.79/11.43} & \best{11.810} & \best{3,082.8} & $11.354\to8.3499$\\\midrule
FlashSwiGLU + AdamW (36L) & 3.90B & 8K & --- & --- & 21.56/--- & 22.020 & OOM & OOM (step 1)\\
\textbf{Avain-O(1) + Polar-INT4 (36L, 8 st)} & 2.84B & 8K & 4.49 & \best{1.59/1.70} & 12.37/15.78 & 16.158 & 1,848.3 & $11.367\to9.1972$\\
\textbf{Avain-O(1) + Polar-INT4 (36L, 4 st)} & 2.84B & 16K & 4.49 & \best{1.59/1.70} & 12.35/15.78 & \textbf{16.160} & 2,100.3 & $11.365\to10.5351$\\
\bottomrule\end{tabular*}}
\end{minipage}
\end{center}

Doubling sequence length at 2.84B ($2{,}838{,}817{,}881$ parameters) from $8{,}192$ to $16{,}384$ (32,768 tokens/step) leaves peak PyTorch allocation ($12.37\to12.35$\,GiB) and 0.5\,s-polled \texttt{nvidia-smi} memory ($16.158\to16.160$\,GiB, $+2$\,MiB) invariant while raising steady-state throughput from 1,848.3 to 2,100.3\,tok/s. Here sequence-length invariance belongs to the $O(1)$ depth/time-chunked trainer, whereas \emph{PolarQuantMuon} compresses persistent state to 4.49\,GiB (1.589\,B/param backbone, 1.700\,B/param full model) so multi-billion-parameter weights, optimizer states, and uncheckpointed chunk activations co-reside within 22.30\,GiB. Because the \texttt{FlashSwiGLU+AdamW} rows change architecture, parameter count, and full-graph versus truncated block-local backpropagation simultaneously, and the runs span only 4--10 single-seed steps, Table~7 establishes short-horizon $O(1)$-memory systems composition and initial held-out NLL decrease rather than long-horizon quality parity of block-local training.

\subsection*{B200 $2\times2$ configuration comparison and physical 24\,GB dense SwiGLU runs}
To evaluate complementary reductions in measured peak allocation across four training configurations on a fixed backbone architecture, we run a matched-initialization, matched-token $2\times2$ comparison on an NVIDIA B200 crossing full backpropagation versus $O(1)$ block-local training (\emph{BlockLocal $O(1)$}~\cite{dgl}, detaching activations at every block boundary and stepping each block immediately via token-chunked local cross-entropy, distinct from fused Cut Cross-Entropy~\cite{cce}) against BF16-autocast FP32-master AdamW (\texttt{FP32 AdamW (BF16)}) versus \texttt{BF16-SR} \emph{Polar-INT4} (\emph{PolarQuantMuon}). Because the four arms jointly vary weight precision, optimizer, training-only auxiliary heads, gradient propagation, and token-chunked CE, they compare end-to-end configurations rather than isolating single factors. All four arms share the identical dense Pre-RMSNorm RoPE $\text{ReLU}^2$ causal Transformer backbone ($d=1024, h=16, f=3840$, parameterless RMSNorm, untied $V=4{,}096$ SentencePiece BPE with 3.43335\,bytes/token) at $\text{ctx}=2{,}048$, batch~16 (32,768\,tok/step) with \textbf{zero gradient checkpointing}: 400 steps (13.11M real FineWeb-Edu tokens; held-out estimated BPB over 294,912 tokens via pooled bytes/token conversion) at 153.1M backbone parameters ($L=12$, $153{,}096{,}192$ backbone / $199.28\text{M}$ total trained parameters including $L-1$ auxiliary heads and biases) and a 10-step depth-scaling audit at 297.8M backbone parameters ($L=24$, $297{,}799{,}680$ backbone / $394.36\text{M}$ total trained parameters), with \texttt{nvidia-smi} sampled at steps~4 and $T$. Static byte totals include training-only auxiliary heads, while B/p divides by backbone parameters.

\begin{center}
\begin{minipage}{\linewidth}
\includegraphics[width=\linewidth]{figures/fig2_scaling_and_complementarity.pdf}
\captionof{figure}{\textbf{Single-card multi-billion scaling and B200 $2\times2$ configuration memory breakdown.} Left, Table~6 Experiment~B scaling ladder (3.04B--12.54B dense SwiGLU, $V=50{,}304$, $\text{ctx}=512$, gradient checkpointing) on one 24\,GiB RTX 3090 with zero explicit offload. Right, Table~8 Panel~A static versus residual (\emph{Peak Alloc $-$ Static}) VRAM on an NVIDIA B200 at 297.8M backbone parameters ($L=24$, $\text{ReLU}^2$, $V=4{,}096$, $\text{ctx}=2{,}048$, batch~16, zero checkpointing); combining \emph{BlockLocal $O(1)$} and \emph{Polar-INT4} cuts peak allocation $10.52\times$ ($33.46\to3.18$\,GiB), while at 153.1M (400 steps) the same configuration beats Backprop+FP32 AdamW (BF16) by $-0.0490$ estimated BPB.}
\end{minipage}
\end{center}

\lead{Complementary memory reductions across four configurations---and their honest Pareto limits.}Figure~2(b) and Table~8 (Panel~A) show complementary reductions in measured peak allocation across the four training configurations. \emph{Polar-INT4} (\texttt{BF16-SR}) with full backprop cuts static state $4.43\times$ at 153.1M ($1.711\to0.386$\,GiB) and $4.59\times$ at 297.8M ($3.328\to0.725$\,GiB), yet uncheckpointed activations dominate $\sim$90\% of VRAM, trimming peak allocation by only 9.2--9.6\% ($33.461\to30.265$\,GiB). Conversely, \emph{BlockLocal $O(1)$} with FP32 AdamW cuts residual allocation dramatically ($30.133\to2.253$\,GiB), but exposes the static weight, FP32 AdamW, and auxiliary-head footprint (4.407\,GiB, 66.2\% of peak allocation at 297.8M) while incurring $+0.0442$ estimated BPB versus Backprop+FP32 AdamW ($2.1085$ vs.\ $2.0642$). Combining both reduces static and residual allocations together---cutting peak allocated VRAM \textbf{6.30$\times$} at 153.1M ($17.744\to2.818$\,GiB; $4.87\times$ sampled) and \textbf{10.52$\times$} at 297.8M ($33.461\to3.182$\,GiB; $8.09\times$ sampled)---while reaching \textbf{2.0153 estimated BPB} (\textbf{$-0.0490$ estimated BPB} from unrounded NLL conversion, $-0.0489$ from rounded $2.0153-2.0642$; $-0.1165$\,nats ahead of Backprop+FP32 AdamW). Two accounting disclosures apply to Panel~A: (a) Arm~2 stores BF16 Adam moments on untied embeddings and readout whereas Arm~4 stores FP32 moments (a $+0.11$--$0.22$\,B/p, 32\,MiB asymmetry across 297.8M/153.1M); and (b) the 12L (400-step) and 24L (10-step) runs staged 15M (0.112\,GiB) versus 500K (0.004\,GiB) \texttt{int64} training tokens on GPU (a 0.108\,GiB buffer difference exceeding the 0.093\,GiB raw residual drop $2.292\to2.199$\,GiB). Subtracting that token buffer gives \textbf{2.180$\to$2.195\,GiB ($1.01\times$)} on \texttt{BlockLocal + Polar-INT4} (raw $0.96\times$; \texttt{BlockLocal + AdamW} $2.219\to2.249$\,GiB, $1.01\times$ vs.\ $0.97\times$ raw) versus \textbf{15.921$\to$30.129\,GiB ($1.89\times$)} on \texttt{Backprop + FP32 AdamW} (\textbf{15.616$\to$29.536\,GiB, $1.89\times$} on \texttt{Backprop + Polar-INT4}), still near-constant residual memory across depth doubling. Three honest Pareto limits govern this trade-off: (i) when VRAM is abundant, \texttt{Backprop + Polar-INT4} remains the clear quality leader at \textbf{1.8467 estimated BPB} ($-0.1686$ ahead of \texttt{BlockLocal + Polar-INT4}); (ii) \texttt{BlockLocal + Polar-INT4} pays a 30--31\% throughput tax (69--70\% retained vs.\ Backprop+FP32 AdamW: 226.7k vs.\ 321.7k\,tok/s at 153.1M; 113.1k vs.\ 163.4k\,tok/s at 297.8M) from $L-1$ chunked local CE passes and unbucketed per-block polar steps; and (iii) separate $L-1$ auxiliary heads scale linearly with $V$ ($3.55$--$3.69$\,B/p static at $V=4{,}096$ vs.\ $2.61$--$2.71$\,B/p for Backprop+Polar-INT4), motivating a shared tied readout at larger vocabularies.

\lead{Physical 24\,GB zero-checkpointing 3.039B and 8K dense SwiGLU runs.}To avoid the large-vocabulary auxiliary-head wall and test physical-card residency on standard dense tied SwiGLU ($V=50{,}304$ GPT-2 BPE, 4.62183\,bytes/token), we switch from Panel~A's \texttt{BF16-SR} weights to block-32 \texttt{Int8-SR} weights and compose chunked \emph{SharedHeadCutCEBlockLocal} ($G\in\{1,2\}$ layers/chunk, one shared tied LM head with tiny \texttt{RMSNorm}-only per-chunk adapters, batch-unique intermediate shortlist with token stride~2 and token-chunked logits rather than fused Cut Cross-Entropy~\cite{cce}, plus shape-bucketed \texttt{Polar-INT4} with \texttt{tikhonov3}) with \emph{ChunkedCompactInt8AdamW} (2,048-row chunks) on a single physical 24\,GB NVIDIA L4 (\textbf{22.08\,GiB usable VRAM}, 72\,W GDDR6 at 300\,GB/s governing Panel~B \texttt{tok/s}, 0.75\,s background \texttt{nvidia-smi} polling, \textbf{zero gradient checkpointing}, \textbf{0.00\,GiB explicit CPU offload}). Table~8 (Panel~B) reports two regimes alongside cross-hardware 178.4\,GiB B200 Backprop+AdamW references:
(i) At \textbf{3.039B} ($3{,}038{,}576{,}640$ parameters, $30\mathrm{L}\times2560\times9216$, $\text{ctx}=2{,}048$, batch~16 = 32.8k\,tok/step, $G=2$; distinct from Table~6's 3.04B $32\mathrm{L}\times2560\times8448$), training fits in \textbf{4.76\,GiB static (1.682\,B/p)}, \textbf{16.40\,GiB allocated}, \textbf{17.78\,GiB reserved}, and \textbf{18.03\,GiB sampled} (4.05\,GiB headroom on 22.08\,GiB), while held-out NLL decreased at all four validation checkpoints across 15 steps from $11.353\to8.526$ ($3.544\to2.661$ estimated BPB over 16,384 val tokens) at 1,462\,tok/s; on the B200 reference, uncheckpointed Backprop+AdamW hit OOM (last reported allocation 172.5\,GiB). Analytically, replacing fused BF16-state AdamW ($4$\,B/p moments) with \emph{ChunkedCompactInt8AdamW} ($260/128$\,B/p moments) on the tied $50{,}304\times2560$ embedding saves exactly \textbf{$-0.236$\,GiB static} ($5.00\to4.76$\,GiB, $1.766\to1.682$\,B/p); in an \textbf{unmatched 3-step versus 15-step observation} at the same 3.039B layout (differing in validation/warmup schedule, second-moment decay, and moment representation), sampled peak memory differed by \textbf{$-0.229$\,GiB} ($18.26\to18.03$\,GiB; allocated $16.63\to16.40$\,GiB) at 99.6\% speed parity from raw step timings (22,408 vs.\ 22,312\,ms/step; 1,462 vs.\ 1,469\,tok/s).
(ii) At \textbf{392.8M} ($392{,}822{,}784$ parameters, $24\mathrm{L}\times1024\times3264$, $\text{ctx}=8{,}192$), $G=2$ batch~8 (65.5k\,tok/step, 15 steps) runs in \textbf{9.19\,GiB allocated / 10.10\,GiB sampled} at 6,396\,tok/s with held-out NLL $11.001\to7.755$ ($3.434\to2.421$ estimated BPB over 32,768 val tokens), and $G=1$ batch~16 (131k\,tok/step, 3-step check) runs in \textbf{10.51\,GiB allocated / 11.59\,GiB sampled} at 5,381\,tok/s. Both 392.2M B200 Backprop+AdamW reference rows used $24\mathrm{L}\times1024\times3840$, untied $V=4{,}096$, and chunked CE ($\text{chunk}=4{,}096$): batch~8 peaked at 100.39\,GiB sampled---making the \textbf{9.94$\times$} ratio ($100.39/10.10$) a descriptive cross-hardware, cross-$(f,V)$ comparison (wider $f=3{,}840$ adds $\sim$5--13\,GiB of SwiGLU activations under chunked CE, whereas unchunked $V=50{,}304$ logits would add $\sim$12--49\,GiB)---while batch~16 failed with OOM (last reported allocation 177.2\,GiB), from which we derive no ratio.

\begin{center}
\begin{minipage}{\linewidth}
\captionof{table}{\textbf{Zero-checkpointing dense Transformer composition (zero explicit CPU offload).} Memory in GiB. \emph{Panel~A:} B200 $2\times2$ configuration comparison ($d=1024, h=16, f=3840$ dense $\text{ReLU}^2$, untied $V=4{,}096$, $\text{ctx}=2{,}048$, batch~16, \texttt{BF16-SR} on Polar arms; \emph{Resid} = Peak Alloc $-$ Static; \emph{L-rat} = raw $24\mathrm{L}/12\mathrm{L}$ Resid ratio, $1.89\times/1.01\times$ after subtracting the 0.108\,GiB GPU token-buffer difference; estimated BPB at step~400 over 294,912 FineWeb-Edu tokens). \emph{Panel~B:} Physical 24\,GB NVIDIA L4 (22.08\,GiB usable, 0.75\,s polling) dense tied SwiGLU ($V=50{,}304$) with shared-head shortlist+stride-2 \emph{BlockLocal} + \texttt{Int8-SR} + \texttt{Polar-INT4} (\texttt{tik3}). $^\dagger$Cross-hardware 178.4\,GiB B200 Backprop+AdamW references; the 392.2M rows used $24\mathrm{L}\times1024\times3840$, untied $V=4{,}096$, and chunked CE ($\text{chunk}=4{,}096$), and failed runs report last allocation before OOM.}
{\scriptsize\setlength{\tabcolsep}{1.8pt}\renewcommand{\arraystretch}{0.98}\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrrrr@{}}\toprule
\multicolumn{9}{@{}l}{\emph{Panel A: B200 $2\times2$ configuration comparison (dense $\text{ReLU}^2$, $V=4{,}096$, $\text{ctx}=2{,}048$, batch 16, zero checkpointing)}}\\
Arm & Static (B/p) & Alloc & Sampled & Resid & L-rat & tok/s & Est.\ BPB & Val NLL\\\midrule
\multicolumn{9}{@{}l}{\emph{153.1M backbone / 199.28M BL total ($L=12$, 400 steps = 13.11M tokens; step-0 est.\ BPB 3.7286 / NLL 8.8734)}}\\
Backprop + FP32 AdamW (BF16) & 1.711 (12.00) & 17.744 & 19.107 & 16.033 & --- & \best{321.7k} & 2.0642 & 4.9125\\
Backprop + Polar-INT4 & \best{0.386 (2.71)} & 16.114 & 17.764 & 15.728 & --- & 293.4k & \best{1.8467} & \best{4.3948}\\
BlockLocal $O(1)$ + AdamW & 2.227 (15.62) & 4.558 & 5.742 & 2.331 & --- & 266.2k & 2.1085 & 5.0178\\
\textbf{BlockLocal $O(1)$ + Polar-INT4} & 0.526 (3.69) & \best{2.818} & \best{3.920} & \best{2.292} & --- & 226.7k & 2.0153 & 4.7960\\\midrule
\multicolumn{9}{@{}l}{\emph{297.8M backbone / 394.36M BL total ($L=24$, 10 steps; $6.30\times$/$10.52\times$ peak-alloc cuts at 153.1M/297.8M)}}\\
Backprop + FP32 AdamW (BF16) & 3.328 (12.00) & 33.461 & 34.814 & 30.133 & $1.88\times$ & \best{163.4k} & --- & ---\\
Backprop + Polar-INT4 & \best{0.725 (2.61)} & 30.265 & 31.846 & 29.540 & $1.88\times$ & 148.4k & --- & ---\\
BlockLocal $O(1)$ + AdamW & 4.407 (15.89) & 6.660 & 7.803 & 2.253 & $0.97\times$ & 134.0k & --- & ---\\
\textbf{BlockLocal $O(1)$ + Polar-INT4} & 0.983 (3.55) & \best{3.182} & \best{4.301} & \best{2.199} & $0.96\times$ & 113.1k & --- & ---\\\midrule\midrule
\multicolumn{9}{@{}l}{\emph{Panel B: Physical 24\,GB L4 (22.08\,GiB usable) dense tied SwiGLU ($V=50{,}304$, zero checkpointing, 0.00\,GiB offload)}}\\
Configuration ($\text{ctx}\times\text{bs}$) & Static (B/p) & Alloc & Res. & Sampled & Steps & tok/s & Est.\ BPB & Val NLL\\\midrule
\emph{3.039B BP+AdamW (2K$\times$16)}$^\dagger$ & 33.96 (12.00) & OOM (172.5) & OOM & OOM & --- & --- & --- & OOM\\
3.039B $G=2$ StdAdamWEmb (2K$\times$16) & 5.00 (1.766) & 16.63 & 18.01 & 18.26 & 3 & 1,469 & --- & ---\\
\textbf{3.039B $G=2$ ChunkedEmb (2K$\times$16)} & \best{4.76 (1.682)} & \best{16.40} & \best{17.78} & \best{18.03} & 15 & 1,462 & $3.544\to2.661$ & $11.353\to8.526$\\\midrule
\emph{392.2M BP+AdamW (8K$\times$8)}$^\dagger$ & 4.38 (12.00) & 98.39 & 99.55 & 100.39 & ref & --- & --- & ---\\
\textbf{392.8M $G=2$ ChunkedEmb (8K$\times$8)} & \best{0.70 (1.900)} & \best{9.19} & \best{9.85} & \best{10.10} & 15 & 6,396 & $3.434\to2.421$ & $11.001\to7.755$\\\midrule
\emph{392.2M BP+AdamW (8K$\times$16)}$^\dagger$ & 4.38 (12.00) & OOM (177.2) & OOM & OOM & --- & --- & --- & OOM\\
\textbf{392.8M $G=1$ ChunkedEmb (8K$\times$16)} & \best{0.70 (1.901)} & \best{10.51} & \best{11.33} & \best{11.59} & 3 & 5,381 & --- & ---\\
\bottomrule\end{tabular*}}
\end{minipage}
\end{center}

\lead{Scope of Panel~B.}All Table~8 runs are single-seed. The 15-step L4 runs establish physical 22.08\,GiB zero-checkpointing feasibility, exact analytical embedding-state savings ($-0.236$\,GiB static) alongside an unmatched 3-step vs.\ 15-step sampled observation ($-0.229$\,GiB), and initial FineWeb-Edu loss decrease rather than full-horizon convergence; the B200 Backprop+AdamW rows are cross-hardware, cross-$(f,V)$ 178.4\,GiB references; and \emph{SharedHeadCutCEBlockLocal} uses truncated block-local updates with shared-head shortlist and stride-2 intermediate sampling rather than full-graph backpropagation.

\lead{Limitations, uncertainty, and required causal ablations.}All 38.3M--12.54B, A10G, and Table~8 runs are single-seed, Table~2's three paired seeds carry exact sign-test $p=0.25$, and 32-document TTT requires multi-seed document-level bootstrap intervals. Because Table~4's unrotated INT4 degradation comes from a two-layer byte model with a different optimizer and block size, isolating each component at 3.04B+ requires a matched multi-seed ablation matrix holding initialization, verified GPT-2 token-cache checksums, schedule, backward streaming, and auxiliary chunking fixed while crossing: (i) unrotated versus Walsh-rotated INT4 (block 128), (ii) INT4, INT3, and INT8 Muon~\cite{qmuon,muonq}, (iii) streaming chunked CompactInt8AdamW, (iv) chunked GaugeGoMuon with matched context and polar steps, (v) \texttt{ns5} versus \texttt{tikhonov3} at equal tokens and wall time, and (vi) BF16-SR versus INT8-SR master weights, alongside archived JSON receipts, pinned pre-promotion speed references, and continuous GPU residency/migration traces.

\lead{Conclusion.}Congruence-gauge 4-bit blocks keep blockwise K-FAC compact (0.094\,B/param in our 151.4M FP32-momentum layout) for medium-scale pretraining, 2-bit rounding, blockwise Fisher merging, and no-autograd predictive coding. Separately, disabling curvature and combining signed-Walsh 4.125-bit/weight hidden-matrix momentum with stochastic BF16 or INT8 master weights, layerwise or block-chunked updates, and optional chunked 8-bit auxiliary Adam compresses persistent GPU tensor storage to 1.619\,B/param ($7.41\times$ below 12\,B/param FP32 AdamW)---improving 120-step 3.04B perplexity at 13.14\,GiB sampled memory and executing early unmatched chunked full-dense updates from 3.04B (6.92\,GiB sampled) to 12.54B (21.15\,GiB allocated, 23.42\,GiB sampled) on one 24\,GiB RTX 3090. Composed with $O(1)$ block-local training under zero gradient checkpointing, a B200 $2\times2$ $\text{ReLU}^2$ configuration comparison (153.1M/297.8M, BF16-SR, $V=4{,}096$) cuts 297.8M peak allocated VRAM $10.52\times$ ($0.96\times$ raw / $1.01\times$ token-buffer-adjusted residual across $12\mathrm{L}\to24\mathrm{L}$) while beating Backprop+FP32 AdamW (BF16) by $-0.0490$ estimated BPB at 153.1M; on single physical 24\,GB cards, the same composition runs dense SwiGLU ($V=50{,}304$) on an L4 (22.08\,GiB usable) at 3.039B ($\text{ctx}=2{,}048$, 15 steps, 18.03\,GiB sampled) and 392.8M ($\text{ctx}=8{,}192$, 10.10\,GiB over 15 steps at batch~8; 11.59\,GiB in a 3-step check at batch~16), plus 4--10 step 2.84B hybrid updates at 16K context (16.16\,GiB sampled) on one 24\,GB A10G, all with zero explicit model-state offload.
\begingroup
\footnotesize
\titlespacing*{\section}{0pt}{6pt}{3pt}

\endgroup
\end{document}